\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\PassOptionsToPackage{dvipsnames,svgnames,x11names}{xcolor}
\documentclass[
  11pt,
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\ifPDFTeX
  \usepackage[OT1]{fontenc}
  \usepackage[utf8]{inputenc}
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[margin=1in]{geometry}
\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\providecommand{\tightlist}{%
  \setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\usepackage{amsmath,amssymb}
\allowdisplaybreaks[1]
\ifLuaTeX
  \usepackage{selnolig}  
\fi
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdftitle={Fixed-time small-value counts for Collatz-type maps},
  colorlinks=true,
  linkcolor={Maroon},
  filecolor={Maroon},
  citecolor={Blue},
  urlcolor={Blue},
  pdfcreator={LaTeX via pandoc}}

\title{Fixed-time small-value counts for Collatz-type maps}
\usepackage{etoolbox}
\makeatletter
\providecommand{\subtitle}[1]{
  \apptocmd{\@title}{\par {\large #1 \par}}{}{}
}
\makeatother
\subtitle{Preprint, corrected V5}
\author{David H. Millner}
\date{15 December 2026}

\begin{document}
\maketitle

\subsection{Abstract}\label{abstract}

We bound the number of positive integers \(n\le H\) whose image under a
Collatz-type map is at most \(H\) at a prescribed logarithmic time. For
the binary shortcut map with odd branch \(n\mapsto(mn+a)/2\), the bound
improves the optimized one-prefix parity count by a power of \(H\) for
each fixed odd \(m\ge5\) and each fixed positive odd \(a\), uniformly
over clock factors \(1.01\le\lambda\le1.04\). A modular support criterion
then gives a power saving for residue-class maps with one expanding
branch. Quantitative ternary examples use multipliers \(100\) and \(31\).
For multiplier \(100\), the saving \(.0002\) holds even for a larger
event certified by a shorter exact prefix; a separate effective
argument gives saving \(.00008\) for the same event. A third theorem
uses a stopped multiplier product to obtain an effective saving for
maps with several unrelated multipliers under a tilted-mean condition.
A companion theorem extends the effective bound to an explicit region
above the critical tilted mean, illustrated by the binary multiplier
31 at clock factor \(\log_2(31)/4\).
For the ternary map with expanding multipliers \(100\) and \(103\),
it gives an explicit saving \(10^{-5}\) at clock factors \(1.04\)
and \(1.02\), each against its own benchmark. A fifth theorem covers every open faster clock between the critical
and zero-tilt means when exactly one branch has multiplier 1. Its
fixed-time counting conclusion is checked in Lean. The effective arguments
do not use the Subspace Theorem. None of the counts impose an
intermediate height restriction.

\subsection{1. Introduction}\label{introduction}

A residue itinerary gives a direct bound for small values at a fixed
time: affine expansion limits how many expanding branches an eligible
itinerary can contain, and the initial residue is determined by the
itinerary. This leaves an arithmetic question. Among the itineraries
allowed by that count, how many can be realized by integers in the
starting interval?

We give several complementary results. The binary result covers a
class of expanding shortcut maps at a common time, including composite
multipliers and offsets that share factors with them. A ternary example
tests whether the argument depends on the binary alphabet: its two
contracting branches have different affine terms, and its expanding
branch has an even multiplier. In each case we compare the bound against
the optimized one-prefix symbolic count for the \textbf{same terminal
event}. The stopped-product theorem treats several expanding branches
without synchronizing separate multiplier counts. It requires a
tilted-mean condition, so it does not replace the preceding results
in all their regimes. We do not claim that the one-prefix benchmark
is the best possible elementary bound. Theorem 4 reoptimizes the tilt
above the critical clock and provides a sufficient stopping criterion
in a new clock range. Theorem 5 removes that extra sufficient gate
throughout the open faster-clock interval when exactly one multiplier is 1.

The estimates concern a single observation time. They do not give
first-passage results, escape of individual trajectories, or a new
result on convergence for the classical \(3n+1\) map. The moment-based estimates that invoke the Subspace Theorem have
ineffective onset. Corollary 2d and Theorem 3 are effective and avoid
that theorem.

\subsection{2. Binary maps}\label{binary-maps}

Let \(m\ge5\) be a fixed odd integer. Set \(c=\log_2m\), let \(h_2\)
denote binary entropy, and write \(C_{m,a}(n)=n/2\) for even \(n\),
\((mn+a)/2\) for odd \(n\), where \(a\) is a positive odd integer.
Define \[
B_m(\lambda)=\max_{0<u\le1}u\,h_2\!\left(\min\left\{\tfrac12,\frac{(1+\lambda)/u-1}{c}\right\}\right).
\] The function inside the maximum extends to zero at \(u=0\).

\textbf{Theorem 1 (binary shortcut maps).} There is an \(\eta_m>0\) such
that, for \(T=\lfloor\lambda\log_2H\rfloor\), \(1.01\le\lambda\le1.04\),
and every positive odd \(a\), \[
\#\{1\le n\le H:C_{m,a}^{T}(n)\le H\}\ll_m a H^{B_m(\lambda)-\eta_m}.
\] The implied constant and the onset are uniform in \(\lambda,a\) for
fixed \(m\); the onset furnished by the proof is ineffective. In
particular every fixed \(a\) gives a power saving, and
\(a\le H^{\eta_m/2}\) still gives a saving of at least \(\eta_m/2\). The
theorem concerns one prescribed time, not first-passage times, eventual
escape or the classical \(m=3\) case.

\subsubsection{2.1. Baseline and word
weights}\label{baseline-and-word-weights}

Put \(b=\log_2H\). Partition \((0,H]\) into shells with upper exponents
\(b-j\), \(j\ge0\). For a shell at large height let
\(\ell=\lfloor b-j\rfloor,\ u=\ell/b\). It has length at most
\(2^\ell\), and its elements are between \(2^{\ell-1}\) and
\(2^{\ell+1}\). Ignore \(O(1)\) small integers separately. Write
\(P=((1+\lambda)/u-1)/c\). If the endpoint is \(\le H\), positivity of
the affine correction gives \(J_T\le P\ell+O_m(1)\), where \(J_i\) is
the number of odd steps among the first \(i\). This caps all earlier
prefixes.

For a fixed prefix of \(k\) steps the parity word is in bijection with a
residue modulo \(2^k\). Indeed, under successive parity bits \(v_i\),
the source residue is \[
n\equiv -a\sum_{v_i=1}2^i m^{-J_{i+1}}\pmod{2^k}.
\] At the first bit where two words differ, their residues differ modulo
the next power of two, since \(a\) is odd. Using \(k=\ell\) and binomial
counting gives the shell comparator
\(\operatorname{poly}(b)2^{\ell h_2(\min(1/2,P))}\). The exponent is
optimal within this single-prefix counting argument: for length \(zb\)
it is \[
(u-z)_++z h_2\!\left(\min\left\{\tfrac12,\frac{1+\lambda-u}{cz}\right\}\right).
\] The second term increases in \(z\) with derivative at most one; the
expression is minimized at \(z=u\). This is not a claim about all
elementary bounds.

In the nonconstant-entropy regime, the derivative of the shell exponent
in \(u\) is \[
-\log_2(1-P)-c^{-1}\log_2((1-P)/P).
\] It decreases strictly with \(u\). In the remaining regime the
exponent is \(u\). The unique maximizing \(u_*\) therefore has
\(p_*=\max(\lambda/c,p_0)\), where \(p_0\) solves \((1-p_0)^{c+1}=p_0\),
and \(u_*=(1+\lambda)/(1+cp_*)\). In particular \(p_*<1/2\). Outside a
small neighborhood of this continuous graph in \((\lambda,u)\), the
parity count alone saves a positive exponent uniformly on the compact
clock interval.

Near the graph use \(t=\lfloor\lambda\ell\rfloor\le T\). Set
\(q=(\lambda-1)\ell,\ R=q-\epsilon\ell\). Discard words with
\(cJ_i<i-.05\ell\) at some \(i\le .11\ell\). To charge these words, give
the first \(\ell\) bits auxiliary independent Bernoulli-\(P\) weights.
Each candidate weighs at least \(2^{-\ell h_2(P)-O_m(1)}\); the prefix
violation creates a downward deviation at least \(.05\ell/c\). Hoeffding
and a union bound give a saving of \(2(.05/c)^2/\ln2\) in the shell
exponent, up to polynomial factors. This use of Bernoulli weights makes
no assertion about independence along genuine integer orbits.

\subsubsection{2.2. Arithmetic concentration and the final
count}\label{arithmetic-concentration-and-the-final-count}

For the undiscarded words use auxiliary Bernoulli-\(w\) weights, with
\(0<w<1/2\). Write \(a_w=-\log_2(1-w)\) and let \(D_2\) be binary
relative entropy. The inverse weight of any eligible \(t\)-bit word is
at most \[
2^{\ell[h_2(P)+D_2(P\|w)+(\lambda-1)a_w]+O_m(1)}.
\] Let \(f_h\) be the law modulo \(m^h\) of \[
Y_h=\sum_{j=1}^h m^{j-1}2^{-E_j},
\] where \(E_j\) is the sum of the first \(j\) independent positive
geometric-\(w\) gaps. The appendix proves that if \[
A=(1+(1-2w)^6)/2<2^{-d},\quad
m^h\|f_h*f_h*f_h\|_2^2<m^{h(1-d)},
\] then the weighted mass of retained words whose normalized source for
offset \(1\) falls in any one circular interval of length \(O(2^{-q})\)
is at most \(\operatorname{poly}(\ell)2^{-dR}\). The parity formula
shows that offset \(a\) multiplies the normalized source by \(a\) modulo
one. Since \(n/2^t\) lies in an interval of length \(O(2^{-q})\), the
preimage is a union of at most \(a\) such intervals. There is at most
one integer per full \(t\)-bit word in the shell. Thus the good-word
count has exponent in \(\ell\) bounded by \(h_2(P)-\Delta\), with
prefactor \(\operatorname{poly}(\ell)a\), where \[
\Delta=(\lambda-1)(d-a_w)-D_2(P\|w)-d\epsilon .
\]

\textbf{Parameters.} For \(m=5\) use \((w,d,h)=(11/26,.9945,6)\); for
\(m=7\) use \((5/14,.982,5)\). The companion integer code gives
respective normalized six-copy moments less than \(527/500\) and
\(1183/1000\) and verifies the exact thresholds. At \(u_*=1\), the gap
before subtracting \(d\epsilon\) is concave in \(\lambda\). At the two
clock endpoints use \(D_2(P\|w)\le (P-w)^2/[w(1-w)\ln2]\): the
deviations are below \(.013,.026\) for \(m=5\), and \(.004,.014\) for
\(m=7\). The bounds \(a_w<.8,.65\), respectively, leave strict slack.

For \(m\ge9\) take \(w=P\) and \(h=1\). Let
\(r=\operatorname{ord}_m2,\ z=(1-w)^r\). The first-digit law around this
cycle is geometric with weights \(w(1-w)^j/(1-z)\), \(0\le j<r\). Its
squared norm is \(V=\frac{w}{2-w}\frac{1+z}{1-z}\). Conditioning on four
copies and using Cauchy--Schwarz on the other two gives an atom upper
bound \(V\), also for arbitrary unit coefficients. Thus it suffices to
show \(V<(1-w)^c\), since then \(d\) can be taken strictly between
\(a_w\) and \(\min(1,-\log_2 A,-\log_m V)\). Indeed \(a_w<1\)
for \(0<w<1/2\), and \((1-2w)^6<1-2w\) gives \(A<1-w\).
At an interior maximum
\(z<(1-w)^c=w/(1-w)\) since \(r>c\). Consequently
\(V<w/[(2-w)(1-2w)]<w/(1-w)\), since \(w<2/7\) there. At a boundary
maximum \(w=\lambda/c\); the following upper bounds for \((w,z)\) and
lower bounds for \((1-w)^c\) suffice:

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
Regime & Upper pair & Lower bound \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(c\ge4.5\) & \((.232,.365)\) & \(.768^{4.5}\) \\
\(4<c<4.5\) & \((.260,.776^6)\) & \(.740^4\) \\
\(m=9\) & \((.330,.683^6)\) & \(.670^{13/4}\) \\
\(m=11,13\) & \((.302,.731^6)\) & \(.698^{15/4}\) \\
\(m=15\) & \((.267,.742^4)\) & \(.733^4\) \\
\end{longtable}

The first two use monotonicity of \((1-1.04/c)^c\) in \(c\), together
with \(r>c\) or the exact orders for \(m=17,19,21\). The companion code
tests the table by rational comparisons.

The maximizing-shell graph is compact. In the \(m\ge9\) case choose the
midpoint of the two bounds for \(d\) on this graph, and extend locally
or use a finite cover with locally fixed \(d\). All margins are strict
and continuous. The same compactness argument applies to the fixed
\(m=5,7\) parameters. Thus one \(\epsilon>0\) and one neighborhood of
the graph give a positive uniform lower bound for \(\Delta\), with \(u\)
bounded away from zero there. Take the minimum saving from the good
words, the guard discard and the exterior shells; then shrink it to
absorb the polynomial factors and shell count. This proves the theorem,
including for nonintegral \(b\).

\subsubsection{2.3. A truncated endpoint-congruence
benchmark}\label{a-truncated-endpoint-congruence-benchmark}

There is a stronger relaxed comparator at \(a=1\). Retain the source's
actual \(\ell\)-bit prefix, allow a full symbolic completion of weight
\(k\) and correction \(B\), and require one integer endpoint in the
image of the whole shell with every reverse congruence up to
\(m^j\le H/(4m^5)\). For dyadic \(H\), take a dominant shell
\((2^{\ell-1},2^\ell]\) and prescribe
\(k_0=\lfloor(T+b-\ell)/c\rfloor-4\) ones in the first \(\ell-1\) bits.
Each such prefix lifts to one integer in the shell. Append that source's
actual next bit and then zeros, so \(k\in\{k_0,k_0+1\}\). The image
under \(x\mapsto (m^k x+B)/2^T\) has width \(>H/(2m^5)\) and upper end
\(<H\), since \(B/m^k<2^\ell/m\). The largest retained modulus is
smaller than the width, so every such word passes simultaneously. There
are \(H^{B_m(\lambda)+o(1)}\) such prefixes. At full precision modulo
\(m^k\), endpoint feasibility in the affine image of the shell is
exactly equivalent to the original orbit count by solving for \(x\). The
relaxed construction is not an integer-orbit lower bound.

\subsection{3. One expanding branch}\label{general-transfer}

Fix integers \(g\ge2\) and \(m>g\) with \(\gcd(g,m)=1\). On residue
\(r\bmod g\), let
\[
 F(x)=\frac{m^{e(r)}x+d_r}{g},\qquad
 e(r)=1_{\{r=r_*\}},\qquad
 d_r\ge0,\quad d_r\equiv-m^{e(r)}r\pmod g.
\]
We call \(r_*\) active. Let \(f_w\) be the law modulo \(m\) of the
affine numerator of a word read backwards up to and including the
first active digit, divided by \(g\) to the power of its length. The
auxiliary digits are independent with weight \(w\) on the active digit
and equal weight \(z=(1-w)/(g-1)\) on the others. Division is interpreted
modulo \(m\). The support is the same for every \(0<w<1\).

\textbf{Theorem 2 (one expanding branch).}
Suppose differences of elements of the support of \(f_w\) generate
\(\mathbb Z/m\mathbb Z\). Write \(c=\log_g m\), \(b=\log_g H\), and
\(h_g(p)=-p\log_g p-(1-p)\log_g((1-p)/(g-1))\).
For \(1<\lambda<c/g\), put \(T=\lfloor\lambda b\rfloor\) and
\[
 B(\lambda)=\max_{0<u\le1}u\,h_g\!\left(
 \min\!\left(\frac1g,\frac{(1+\lambda)/u-1}{c}\right)\right).
\]
There are \(C,\eta>0\) such that at most \(C H^{B(\lambda)-\eta}\)
positive integers \(x\le H\) satisfy \(F^T(x)\le H\), with no restriction
on intermediate iterates. Constants and the saving may be chosen
uniformly on compact subintervals of this clock range for a fixed map.
The onset in this proof is ineffective.

For example, two neutral offsets differing by a unit modulo \(m\) suffice:
put either neutral digit immediately after an active digit, giving
normalized offsets differing by that unit divided by \(g\). This
applies to the two neutral offsets \(0,1\) in the ternary maps below.

\emph{Proof.}
For a word of length \(t\), with \(J_i=\sum_{j<i}e(r_j)\), the affine
numerator is \(B=\sum_{i<t}d_{r_i}g^i m^{J_t-J_{i+1}}\); the source
residue is \(-\sum_{i<t}d_{r_i}g^i m^{-J_{i+1}}\bmod g^t\).
At the first different digit \(i\) the two normalized digit
contributions differ modulo \(g\), since
\(d_r m^{-e(r)}\equiv-r\bmod g\), and earlier terms agree. This gives
the bijection between words and residues even for composite \(g\).

For each nontrivial character \(\xi\) of \(\mathbb Z/m\mathbb Z\),
\(|\widehat f_w(\xi)|<1\): equality would make the character constant on
the support. This strict bound is uniform on compact \(w\)-intervals
because the defining geometric tail is uniformly small. For even \(S\)
independent copies and arbitrary unit coefficients, Fourier inversion
and H\"older bound a one-digit atom by
\(m^{-1}\sum_\xi|\widehat f_w(\xi)|^S\). The corresponding bound on the
source side, modulo \(g\), is \([1+(g-1)|w-z|^S]/g\). To see the latter,
normalize the numerator on a prefix of length \(i\) by the common
multiplier \(m^{J_i}\) on the fixed shape. After releasing the shape
restrictions, use the functional
\(\sum_{j<i}d_{r_j}g^j m^{-J_{j+1}}\), with the active counts of the
actual word. Its next normalized digit, after earlier digits are
revealed, is a unit multiple of \(-r\bmod g\);
earlier terms contribute only the fixed carry. Both bounds tend to the
uniform atom. When \(w<1/g\), choose \(S\) even and \(d>-\log_g z\)
so that the atoms are at most \(m^{-d}\) and \(g^{-d}\). The choice is
uniform for \(w\) in any compact interval strictly below \(1/g\) and
above zero.

We detail the passage to the common clock. On a shell
\((g^{b-j-1},g^{b-j}]\), take \(\ell=\lfloor b-j\rfloor,\ u=\ell/b\),
and \(P=((1+\lambda)/u-1)/c\). Ignore the bounded smallest shells.
The shell has length \(O(g^\ell)\), and \(F^T(x)\le H\) implies
\(J_T\le P\ell+O(1)\). The elementary exponent is the function maximized
in \(B(\lambda)\). In the entropy regime its derivative is
\(-\log_g z_P-c^{-1}\log_g(z_P/P)\), where \(z_P=(1-P)/(g-1)\);
this follows from \(h_g(P)-Ph_g'(P)=-\log_g z_P\).
The derivative decreases strictly as \(u\) increases until the maximum
or boundary; outside the entropy regime it is \(1\).
The maximizing frequency is \(\max(\lambda/c,p_0)\), with \(p_0\)
the unique solution of \(p_0=((1-p_0)/(g-1))^{c+1}\) in \((0,1/g)\).
Thus in a uniform neighborhood of the maximizing shell one may take
\(w=P\) in a compact interval as above. Elsewhere the elementary
count already saves a positive exponent.

Choose \(0<\rho\le\min(.01,1/(8S),\lambda-1)\), uniformly on a
compact clock band, and read \(t=\lfloor(1+\rho)\ell\rfloor\le T\).
Set \(q=\rho\ell\), \(R=q-\varepsilon\ell\), and take \(S\) consecutive
stopped chunks after \(U=\lceil .06\ell\rceil\). Use the score
\(\max_i(i+c(s-s_i))\) for local active counts \(s,s_i\).
The first crossing of \(R\) has length at most \(\lceil R\rceil\)
and affine numerator \(O(\ell g^R)\). The \(S\) chunks fit before \(t\).
Discard words violating \(cJ_i\ge i-.05\ell\) for \(i\le .10\ell\):
since \(cP>1\), Hoeffding and the weight-to-count conversion on the first
\(\ell\) digits save a uniform positive exponent. At the first
maximizing cut the guard gives \(ck\ge U-.05\ell+R>q\) for the
cumulative active count through that chunk; subsequent counts are nondecreasing.
The remaining length \(M\) at each start exceeds \(q\).

Freeze the chunk shapes and exterior. The normalized source
contribution of each chunk is \(g^{-M}[-m^{-k}B]_{g^M}\), with brackets
denoting least nonnegative residues. On a grid of \(g^{\lfloor q\rfloor}\)
cells, a balanced collision of \(S\) rounded copies gives
\(D=g^MA-m^kB'\), with \(|D|\ll\ell g^R\) and
\(|B'|\ll_S g^{M-q}\). For nonzero \(D\) neither coordinate is zero,
by \(M,ck\ge q\). As in Appendix~A, use the integer-vector Subspace
Theorem with coordinate forms at the primes dividing \(gm\) and forms
\((X-Y,Y)\) at infinity, for \(X=g^MA,Y=m^kB'\). The product is
\(O_S(|D|g^{-q})\): the factors \(g^{-M}\) and \(m^{-k}\) come from
disjoint finite places. The height is at most exponential in \(\ell\).
Since \(X/Y\to1\), the finitely many rational lines leave no
nonzero \(D\) for large \(\ell\).

Split the exact numerator at a maximizing index \(i\), with \(n\)
active digits on its right. The two congruences are modulo \(g^i\)
and \(m^n\) and depend on disjoint digit sets. If nonempty, the right
piece starts active; passing a neutral digit would have increased the
score. Normalize by its fixed power of \(g\) and read backwards in
groups ending at an active digit. After a group's full digits are
revealed the next modular digit has the same atom bound with updated
unit coefficients and fixed target. Dropping length restrictions on
these groups only increases the unnormalized weight. The resulting
moment bound is \(O(g^{-d(i+cn)})=O(g^{-dR})\). H\"older for the \(S\)
actual chunks preserves the exponent; shape choices cost a polynomial,
and exterior weights sum to at most one for each shape tuple.
Rounding changes the target by only a bounded number of grid cells.

One long word gives at most a bounded number of shell integers. Its
inverse weight is bounded by
\(g^{\ell[h_g(P)+\rho a_w]+O(1)}\) with \(a_w=-\log_g z\).
The saving is therefore \(\rho(d-a_w)-\varepsilon d>0\) for sufficiently
small fixed \(\varepsilon>0\). The guard and far-shell bounds, and
absorption of polynomial factors, finish the proof. \(\square\)

\subsection{4. Quantitative ternary examples}\label{a-three-branch-example}

Let \(G_m(n)=n/3\), \((mn+2)/3\), or \((n+1)/3\) for \(n\bmod3=0,1,2\),
respectively, with \(m\equiv1\bmod3\). Use \(m=100\), \(c=\log_3 100\),
\(b=\log_3 H\), and \(T=\lfloor1.04b\rfloor\). Count starting integers
\(1\le n\le H\) with \(G_{100}^T(n)\le H\), no cap on intermediate
iterates. Let \[
h(p)=-p\log_3p-(1-p)\log_3((1-p)/2).
\] \textbf{Corollary 2a (multiplier 100 at full time).} At \(p=1.04/c\), the optimized
one-prefix ternary exponent is \(h(p)=.98434796619\ldots\). The number
of eligible starts is \(O(H^{h(p)-.0002})\), hence \(O(H^{.98415})\).

\subsubsection{4.1. The two modular tests}\label{the-two-modular-tests}

Write each branch as \(x\mapsto(m^{e_i}x+d_i)/3\), where \(e_i=1\) only
for residue 1 and \(d_i=(0,2,1)\) on residues \((0,1,2)\). With
\(J_i=\sum_{j<i}e_j\), \[
3^tG_m^t(n)=m^{J_t}n+B,\quad B=\sum_{i<t}d_i3^i m^{J_t-J_{i+1}},
\qquad n\equiv-\sum_{i<t}d_i3^im^{-J_{i+1}}\pmod{3^t}.
\] Different words that first differ at coordinate \(i\) have distinct
source residues already modulo \(3^{i+1}\) because the three \(d_i\)'s
are distinct modulo 3 and \(m\equiv1\bmod3\). This gives a bijection.
The abstract branch alphabet is ternary, not binary, and the neutral
residue-2 branch has a nonzero translation.

With auxiliary active probability \(w\) and equal neutral probabilities
\(z=(1-w)/2\), use the same stopped score \(\max_i (i+c(s-s_i))\) in
base 3. Appending a digit with activity \(e\) updates the score to
\(\max(L+1,h+ce)\). Stop a chunk at first crossing \(R\); it has length
\(\le\lceil R\rceil\) and score \(R\le h<R+c\). Since \(d_i\le2\), its
numerator is \(O(L3^R)\). Any maximizing cut either has an empty right
portion or its right portion starts with an active symbol: passing a
neutral symbol would otherwise add one to the score.

For a fixed shape and environment, use normalized chunk shift
\(3^{-M}[-m^{-k}B]_{3^M}\), with \(M\) the remaining length and \(k\)
the cumulative active count through the chunk's end. Round to grid
\(Q=3^{\lfloor q\rfloor}\). A balanced triple-vs-triple collision gives
a lifted relation \(D=3^M A-m^k B'\), with \(|D|=O(L3^R)\),
\(|B'|=O(3^{M-q})\). If \(M,ck\ge q\), a nonzero \(D\) forces both
coordinates nonzero. The integer-vector Subspace Theorem uses
\((X-Y,Y)\) at infinity and coordinates at 3 and all primes dividing
\(m\), giving product \(\ll |D|3^{-q}\) and finitely many rational
lines; \(X/Y\to1\) excludes a nonzero \(D\). The composite
\(100=2^2 5^2\) simply uses both multiplier-side primes 2 and 5 with their full
multiplicities. This is the same separation lemma with 3 as the
denominator.

Split at the maximizing index \(i\); let \(n\) be the number of active
symbols on the right. The exact equality separates into a left
congruence modulo \(3^i\) and a right congruence modulo \(m^n\). On the
left normalize by the common multiplier on the fixed shape. After
releasing it, use \(\sum_{j<i}d_{r_j}3^j m^{-J_{j+1}}\) with the actual
cumulative active counts of each word. The next ternary digit is the
signed sum of six fresh symbols plus a known carry modulo 3. Its largest atom is bounded by \[
A_3=\frac{1+2|(3w-1)/2|^6}{3}
\] by Fourier inversion on the three-element group. On the right
normalize by dividing by \(3^{|V|}\). Read backwards until the first
active symbol, including all neutral translations; repeat for each
active group. Group weights are exactly the original probabilities since
a nonempty right suffix starts active. Removing fixed-length
restrictions enlarges their unnormalized mass. The first normalized
group modulo \(m\) has law \(f\) satisfying \[
f(x)=w\,1_{3x=2\bmod m}+z\,f(3x)+z\,f(3x-1).
\] After revealing the entire group, the remaining groups acquire a unit
coefficient after factoring out one \(m\). Hence if
\(C=m\|f*f*f\|_2^2\), each group of six copies has atom \(\le C/m\) by
Fourier Hölder for arbitrary units and target. Iteration is valid by
revealing complete groups before the next test. The two congruences use
disjoint symbols. If \(A_3<3^{-d}\) and \(C<m^{1-d}\), the six-copy moment
of a single rounded chunk has bound \(O(3^{-d(i+cn)})=O(3^{-dR})\). Six
actual chunks combine by Fourier Hölder even with distinct shapes. There
are polynomially many shape tuples, and exterior weights sum to at most
one for each tuple; rounding and exterior shifts enlarge the target by
only a constant number of cells. No conditioning denominator enters.

\subsubsection{4.2. Moment certificates and exponent
comparison}\label{moment-certificates-and-exponent-comparison}

Use \(w=1/4,z=3/8,d=.96\). Starting from a coordinatewise upper bound 1
and applying 140 upward-rounded iterations of the displayed law yields
exact \(C<6/5\); the displayed upper approximation is
1.1769622203742311. The checks \(6^{25}<5^{25}100\) and
\(131073^{25}<3\cdot131072^{25}\) give the odd-side and ternary-side
moment inequalities. Starting at zero and rounding downward produces a
lower certificate for the \(m=31,w=.333\) control: \(C>1.10\). There
\(31z^{\log_3 31}<1.10\) by \(z<.334\) and \(\log_3 31>3.1\), so the
analogous one-group moment gate at that tilt cannot attain \(d>a_w\).
This is a failure of that sufficient test, not of the underlying theorem
or every other parameter choice.

For shells with upper exponents \(b-j\), let
\(\ell=\lfloor b-j\rfloor,\ u=\ell/b\). There are \(O(b)\) shells and
each has length \(2\cdot3^{b-j-1}<2\cdot3^\ell\). A full \(\ell\)-digit
ternary word therefore has at most two lifts in its shell; this constant
factor does not change the exponent. Count the bounded smallest shells
directly. Positivity gives \(J_T\le P\ell+O(1)\),
\(P=((2.04/u)-1)/c\). The parity-only exponent on the shell is
\(u h(\min(P,1/3))\); shorter prefixes need a lift multiplicity and
longer ones offer no improvement with this sole weight cap. In the
entropy regime the derivative is \(-\log_3 z_P-c^{-1}\log_3(z_P/P)\),
\(z_P=(1-P)/2\), decreasing with \(u\). It is \(>.55\) throughout
\(.999\le u\le1\) using \(4.18<c<4.2\), \(.247<P<.25\),
\(-\log_3 z_P>.8\), and \(z_P/P<3\). Below the entropy regime the
derivative is 1. Thus the maximum is at \(u=1\), and shells \(u\le.999\)
save at least .00055 in units of \(b\).

Near \(u=1\), take
\(t=\lfloor1.04\ell\rfloor\le T,\ q=.04\ell,\ R=q-.0001\ell\). Discard
words having \(cJ_i<i-.05\ell\) for some \(i\le.11\ell\); under
auxiliary active probability \(P\) and equal neutral probabilities,
every eligible \(\ell\)-digit prefix has weight
\(\ge3^{-\ell h(P)-O(1)}\). The union bound and Hoeffding give a saving
of \(2(.05/c)^2/\ln3>.00025\) in \(\ell\), so more than .0002 in \(b\)
after polynomial losses. Start stopping at \(U=\lceil .06\ell\rceil\).
Six chunks each consume \(\le\lceil R\rceil\), so fit with \(M>q\) at
each start. The first maximizing position is before \(.11\ell\); the
retained inequality gives \(ck\ge U-.05\ell+R>q\) there. Subsequent
\(k\) are nondecreasing. The normalized source interval has length \(O(3^{-q})\).

For good words, \(a_w=-\log_3 z<.9\) by \(8^{10}<3^{19}\). Writing
\(D_3\) for Bernoulli relative entropy in base 3, the inverse mass is at
most \(3^{\ell[h(P)+D_3(P\|w)+.04 a_w]+O(1)}\). Since \(|P-w|<.003\),
the KL term is at most \(.003^2/(w(1-w)\ln3)<.000048\). The arithmetic
gain is \[
.04(d-a_w)-D_3(P\|w)-.0001d>.0022.
\] Together the three shell estimates give the claimed .0002 saving,
absorbing all polynomial factors. This counts genuine integer sources,
not auxiliary trajectories.

\subsubsection{4.3. Short prefixes for multiplier 100}\label{short-prefix}

\textbf{Corollary 2b (short exact prefix).}
Keep \(b=\log_3H\), \(T=\lfloor1.04b\rfloor\), and \(p=1.04/\log_3 100\).
In the shell \((3^{b-j-1},3^{b-j}]\), let
\(\ell=\lfloor b-j\rfloor\), \(t=\lfloor1.004\ell\rfloor\).
The number of positive \(x\le H\) for which
\[
 G_{100}^{t}(x)\le 3^{T-t}H
 \tag{S}
\]
is \(O(H^{h(p)-.0002})\). The count includes all \(x\) with terminal
value at most \(H\) at time \(T\), since every step is at least \(x/3\).
No later steps need to be tested in (S).

For \(J_t\) the active count, (S) gives \(J_t\le P\ell+O(1)\) with
the same \(P=((2.04/u)-1)/c\) as in Corollary 2a. Keep its guard, tilt
\(w=1/4\), \(d=.96\), and six chunks, but use \(q=.004\ell\),
\(R=q-.00001\ell\). They take at most \(.024\ell+O(1)\) steps after
\(U=\lceil .06\ell\rceil\); the first cut is before \(.11\ell\), so
\(ck\ge U-.05\ell+R>q\) and \(M>q\). The normalized source interval
has length \(O(3^{-q})\). At \(.999\le u\le1\),
\(4.191<c<4.192\) implies \(.248<P<.25\), so
\(D_3(P\Vert w)<.00002\). The inverse weight costs
\(h(P)+D_3(P\Vert w)+.004a_w\) per unit \(\ell\).
Consequently the arithmetic gain strictly exceeds
\[
 .004(.96-.9)-.00002-.00001(.96)=.0002104 .
\]
This covers the loss from \(u\ge.999\) and polynomial factors. The guard
and exterior shells already save more than \(.0002\) by the same
short-prefix budget. This proof retains the ineffective separation.

\subsubsection{4.4. Quantitative corollary for multiplier 31}\label{m31}

\textbf{Corollary 2c (multiplier 31).}
For \(c=\log_3 31\) and \(T=\lfloor1.04\log_3H\rfloor\), the number of
positive \(x\le H\) with \(G_{31}^{T}(x)\le H\) is
\[
 O(H^{h(1.04/c)-.000001}).
\]
Here the one-prefix exponent \(h(1.04/c)\) is approximately
\(.999999229745\). Neither a guard on the intervening orbit nor
integrality of any auxiliary random word is part of the statement.

Use the same tilt as the six-copy negative control:
\(w=.333,\ z=.3335\). For eighteen copies the squared ninefold
cyclic convolution of the upper renewal law gives normalized moment
less than \(1.001<31^{1/2500}\); the exact checker also gives a source
atom below \(3^{-.9996}\) and \(a_w<.99955\).
Take \(d=.9996,\ q=.04\ell,\ R=q-10^{-7}\ell\). Eighteen chunks use
at most \(.72\ell+O(1)\) steps after \(U\); the first maximizing cut
is before \(.11\ell\) and the original guard applies. Near the upper
shell, \(.9999\le u\le1\), the enclosure
\(3.12574<c<3.12576\) gives \(.3327<P<.3328\).
The shell derivative exceeds \(.99\) there; its monotonicity from
Theorem~2 makes \(u=1\) the maximum. Away from this band the saving is
at least \(.000099\). The guard saves more than \(.0004\) in \(\ell\);
the KL penalty is at most \(.0003^2/[w(1-w)\ln 3]<.00000041\).
The arithmetic gain exceeds
\(.04(.9996-.99955)-.00000041-.9996\cdot10^{-7}>1.49\cdot10^{-6}\)
in \(\ell\). This proves the claimed saving after the shell sum. The
six-copy control and the eighteen-copy proof have the same map, clock
and tilt; the former remains a failure of that particular sufficient
test.

\subsubsection{4.5. An effective bound for the short-prefix event}\label{effective}

\textbf{Corollary 2d (effective alternative).}
Under the hypotheses and notation of Corollary 2b, the count in (S)
is \(O(H^{h(p)-.00008})\) with effective constants. The following
proof does not use the Subspace Theorem.

Set \(q=t-\ell\), \(k=\lfloor q/c\rfloor\), \(c=\log_3 100\),
\(p=1.04/c,\ z=(1-p)/2,\ a=-\log_3z,\ \gamma=\log_3(z/p)\).
The auxiliary independent weights are \(p,z,z\). Write
\(E=3^{(a+\gamma P)\ell}\); here \(h(p)=a+\gamma p\).
Bounded \(\ell\) can be absorbed effectively. The words with fewer than
\(k\) active letters in the first \(\ell\) places contribute at most
\(O(10^k(2.1)^\ell)=O(3^{.68\ell})\), by the generating function
at activity variable \(1/10\) and the bounded shell multiplicity.

Split all other words as \(UWV\): \(U\) ends exactly at the \(k\)-th
active letter and has length \(L\); \(UW\) has length \(\ell\);
\(V\) has length \(q\) and \(r\) active letters. Record also
\(g_0=\max_{0\le i\le L}(i-cJ_i(U))\). There are polynomially many
records \((L,g_0,r)\): the maximum defining \(g_0\) is one of
the \((L+1)(k+1)\) possible values \(i-cj\). Let \(\pi(L,g_0)\)
be the auxiliary probability
of the specified stop and excess in \(U\), and let
\(F_q(r)=\Pr(\operatorname{Bin}(q,p)=r)\).

First retain \(UW\). It has \(J_\ell\le P\ell-r+O(1)\);
its inverse weight is \(O(E3^{-\gamma r})\), and each word has at
most two shell lifts. Summing the unrestricted \(W\)-weights gives
\[
 N_{L,g_0,r}\ll E3^{-\gamma r}\pi(L,g_0).
 \tag{P1}
\]
Next retain \(WV\). At fixed \(L,k,W,V\), the normalized source
contribution of \(WV\) is fixed. The contribution of \(U\) is, modulo
one, \(A_U/100^k-B_U/(3^t100^k)\) with
\(3^tA_U\equiv B_U\bmod100^k\). The affine numerator satisfies
\(0\le B_U\le2L100^k3^{g_0}\) and \(B_U/100^k\le3^L-1\).
Thus the error is at most \(3^{-q}\). The normalized shell interval is
\(O(3^{-q})\), while \(100^k\asymp3^q\); only boundedly many
\(A_U\bmod100^k\) can work. A residue leaves \(O(L3^{g_0})\) possible
numerators, each fixing \(U\) by the affine source bijection at fixed
\(L,k\). Since \(WV\) has at most \(P\ell-k+O(1)\) active letters,
its inverse weight is \(O(E3^{a(q-L)-\gamma k})\). Summing over
\(W\) and \(V\) gives
\[
 N_{L,g_0,r}\ll \ell E3^{a(q-L)-\gamma k+g_0} F_q(r).
 \tag{P2}
\]
This is where exact integer source residues enter the second projection.

Take the geometric mean of (P1) and (P2) with weights \(7/8,1/8\).
The factor \(3^{-7\gamma r}F_q(r)\) is at most
\(J^q\), where \(J=1-p+p3^{-7\gamma}\).
For the position \(E_j\) of the \(j\)-th active letter, the gaps are
independent positive geometric-\(p\) variables in the auxiliary law.
Since \(g_0=\max_{1\le j\le k}(E_j-1-c(j-1))\),
\[
 \pi(L,g_0)3^{(g_0-aL)/7}\le
 \mathbb E\,3^{(g_0-aE_k)/7}
 \le 3^{(c-1)/7}\sum_{j=1}^k C_1^j C_0^{k-j},
\]
where the geometric-series expressions are
\[
 C_0=\frac{p3^{-a/7}}{1-(1-p)3^{-a/7}},
 \qquad
 C_1=100^{-1/7}\frac{p3^{(1-a)/7}}{1-(1-p)3^{(1-a)/7}}.
\]
Let \(C_*=\max(C_0,C_1)\). Summing records, the resulting bound is
\(\operatorname{poly}(\ell)\,E
[3^{aq-\gamma k}J^q C_*^{7k}]^{1/8}+O(3^{.68\ell})\).
The gain per extra digit is
\[
 \delta=-\frac18\left[a+\log_3 J+
             \frac{7\log_3 C_*-\gamma}{c}\right]>.020 .
\]
For reproducibility, the exact checker uses
\(.24810<p<.24812,\ .37594<z<.37595,\ C_0<.6234,\ C_1<.57,\
J<.7655\). It checks
\((3^{.16}J/z)^c C_*^7(p/z)<1\) by rational powers, proving the
strict inequality for \(\delta\). This saving with \(q=.004\ell+O(1)\)
absorbs the polynomial factors. Finally
\((a+\gamma P)\ell=(a-\gamma/c)\ell+(2.04\gamma/c)b\),
increasing in \(\ell\) even after subtracting the saving; the top
shell gives \(h(p)-.00008\). All margins, polynomial losses and finite
thresholds in this proof can be bounded effectively. \(\square\)

\subsection{5. An effective criterion for several multipliers}
\label{stopped-product-criterion}

\textbf{Theorem 3 (effective stopped-product criterion).} Fix an integer
base \(d\ge2\) and a positive-integer map \[
F(n)=(m_r n+a_r)/d,\qquad n\equiv r\pmod d,
\] where each \(m_r\ge1\) is coprime to \(d\), each \(a_r\ge0\), and
\(m_r r+a_r\equiv0\pmod d\). Define \(c_r=\log_d m_r\). Let \(\gamma>0\)
be the unique root of \(\sum_r(d m_r)^{-\gamma}=1\), put
\(\pi_r=(d m_r)^{-\gamma}\), and set \(\mu=\sum_r\pi_r c_r\). If
\(1<\lambda\le\mu\), then for \(T=\lfloor\lambda\log_d H\rfloor\) and
some effective \(\eta>0\), \[
\#\{1\le n\le H:F^T(n)\le H\}=O(H^{B-\eta}),\quad B=(1+\lambda)\gamma .
\] The bound does not impose an intermediate height cap. No relation
among the multipliers is required other than coprimality with \(d\).

\subsubsection{5.1. Baseline and
reductions}\label{baseline-and-reductions}

Write \(b=\log_d H\), and partition positive starts into shells
\(d^{\ell-1}<n\le d^\ell\) for integral \(\ell\), allowing \(\ell=0\)
for \(n=1\). Positivity of the offsets forces the total log-multiplier
of the first \(T\) symbols to be at most \(W=b+T-\ell+1\) on this event.
In particular every shorter prefix has log-multiplier at most \(W\).

Every itinerary of length \(i\) specifies one residue modulo \(d^i\),
and conversely. The induction lifts a class modulo \(d^i\) to \(d\)
classes; their images after \(i\) steps differ by multiples of the
product of the first \(i\) slopes' numerators, a unit modulo \(d\). Thus
each shell has at most one start per \(\ell\)-symbol prefix.

For probability vector \(p\) on the symbols, its base-\(d\) entropy
satisfies \[
h_d(p)\le-\sum_r p_r\log_d\pi_r=\gamma\left(1+\sum_r p_r c_r\right)
\] by relative entropy. At the shell \(u=\ell/b\), the budget per symbol
is \(P(u)=(1+\lambda)/u-1\). Hence the elementary entropy exponent
\(u\max_{\sum p_rc_r\le P(u)} h_d(p)\) is at most \(B\). At
\(u=(1+\lambda)/(1+\mu)\le1\) it equals \(B\), with \(p=\pi\); types
with slack and shells approaching \(u\) give the same asymptotic
benchmark despite rounding. If all costs equal \(\mu\), instead take
\(\ell=\lfloor(1+\lambda)b/(1+\mu)\rfloor\); then
\(W\ge\mu\ell\) and every length-\(\ell\) word is allowed. This identifies the optimized shell-length-or-shorter
single-prefix symbolic exponent using only the unadjusted budget \(S_j\le W\).
If \(\min_r c_r=0\), appending a zero-cost symbol shows that longer symbolic
prefixes cannot improve this benchmark. If \(\min_r c_r>0\), the tighter budget
\(S_j\le W-(T-j)\min_r c_r\) is available; we make no comparison with that adjusted count.

\subsubsection{5.2. Effective proof}\label{effective-proof}

Use a fixed \(0<\delta<\lambda-1\). For all nonsmall shells set
\(q=\lfloor\delta\ell\rfloor\) and \(t=\ell+q\le T\) for sufficiently
large \(H\), even in the top shell. Write
\(E=d^{\gamma(\ell+W)}=O(H^B)\), the inverse-weight bound on eligible
\(\ell\)-prefixes under the auxiliary product law \(\pi\). This law
counts itineraries; no stochastic assumption on integer orbits is made.

Stop the prefix \(U\) at the first time its numerator product \(P\)
reaches \(d^q\), and denote its length by \(L\). Put \(c_*=\max_r c_r\).
We have \(d^q\le P<(\max m_r)d^q\) and \(L\ge q/c_*\). With partial
numerator products \(P_i\) including \(P_0=1\), define
\(g=\max_{0\le i\le L}(i-\log_dP_i)\). Fix
\(0<\epsilon\le\gamma/(2c_*)\).

\textbf{Bad prefix estimate.} Bad means \(L>\ell\) or \(g>\epsilon q\).
In the first case the deficit at \(\ell\) exceeds \(\ell-q\), which is
at least \(\epsilon q\) if \(\delta\) is small enough; for arbitrary
\(\lambda\), choose \(\delta<1/(1+\epsilon)\) as well. In the second
case the same deficit is witnessed in the initial \(\ell\) symbols
unless the first case already applies. Since \(\mu>1\), an effective
\(\tau>0\) has \(\rho=\sum_r\pi_r\exp(\tau(1-c_r))<1\). For example take
\(\tau=4(\mu-1)/c_*^2\). The log-moment bound used here is
\(\log\mathbb E e^{\tau X}\le\tau\mathbb E X+\tau^2c_*^2/8\) for \(X\)
in an interval of length \(c_*\). Indeed the second derivative of the
log moment is a variance under a tilted law and is at most \(c_*^2/4\);
integrate twice from zero. The union bound over all prefix lengths gives
probability \(O(e^{-\tau\epsilon q})\), via \(\sum_{i\ge0}\rho^i\).
Multiply by \(E\) to count bad starts.

\textbf{Good suffix estimate.} Split the length-\(t\) word as \(UV\),
and freeze \(L\) and the histogram of \(U\). There are polynomially many
types and \(P\) is fixed in each. Let \(B_U\) be the integer offset of
\(U\). Its exact affine expansion gives \[
0\le B_U/P=\sum_{i=0}^{L-1}a_{r_i}d^i/P_{i+1}\le (\max a_r)L d^g .
\] For a fixed \(V\) with numerator multiplier \(R\) and integer offset
\(C_V\), integrality of the iterate gives \[
P n+B_U\equiv-d^L R^{-1} C_V\pmod {d^t}.
\] The inverse exists by the hypothesis on the branch multipliers. Since
\(Pn\le O(d^t)\) and \(B_U\le O(Ld^{q+\epsilon q})\), there are \(O(1)\)
possible multiples of \(d^t\) when the congruence is written as an
equality, for sufficiently large \(\ell\) (use \(\epsilon\delta<1\)). At
each one, the permitted variation of \(B_U\) leaves at most
\(O(1+Ld^{\epsilon q})\) choices for \(n\), whose product \(Pn\) has
spacing \(P\).

All eligible \(V\) have multiplier budget \(W-\log_d P\). Their count is
at most \(d^{\gamma(t-L+W-\log_dP)}\), since each has at least the
reciprocal of that quantity as product weight. The exponent in the
product of these two estimates, relative to \(E\), is at most \[
\epsilon q+\gamma(q-L-\log_d P)\le\epsilon q-\gamma L\le -\gamma q/(2c_*) .
\] The polynomial factors in the good estimate are absorbed by the power
saving. Small shells, for example \(\ell\le Bb/2\), contribute
\(O(H^{B/2})\); on the remaining shells \(q\ge \delta Bb/2-O(1)\).
Summing establishes the theorem with an effective exponent and
threshold.

\subsubsection{5.3. Independent multipliers 100 and
103}\label{independent-multipliers-100-and-103}

\textbf{Corollary 3a (clock 1.04).}

Use \(d=3\), \((m_r,a_r)=(1,0),(100,2),(103,1)\) on residues \(0,1,2\),
and \(\lambda=26/25=1.04\). The root satisfies \(1/4<\gamma<1/3\): for
the lower bound \(3^{1/4}<4/3\) and both multipliers have fourth root
\(<4\); for the upper bound \(3^{1/3}>36/25\) and both multipliers have
cube root \(>23/5\). As \(300,309<7^3\) and \(100,103>3^4\), the tilted
mean exceeds \(8/7>26/25\). Also \(c_*<5\), and
\(B=(26/25+1)\gamma>0.51\) (numerically \(B\approx0.6723203\)).

Choose \(\delta=3/100<\lambda-1=1/25,\ \epsilon=1/40,\ \tau=1/25\). In
the top shell the clock check holds for \(b\ge203\), since
\(1.03(b+1)\le1.04b-1\). Hoeffding gives \(\log\rho\le-1/175+1/200<0\).
The bad-prefix loss per extra digit is \(\tau\epsilon/\ln 3>1/1100\),
since \(\ln 3<11/10\). The good bound loses at least
\(\gamma/(2c_*)>1/40\) per extra digit. Cut the small shells instead at
\(\ell\le b/2\); they cost only \(O(H^{1/2})\). Every other shell has
\(q\ge 3b/200-1\). Thus the dominant raw saving is greater than
\(3/220000=0.000013636\ldots\), before polynomial factors, and \[
\boxed{\eta=1/100000=0.00001}
\] is an explicit conservative choice, including the shell and type
summations for sufficiently large \(H\).

\subsubsection{5.4. The shorter fixed
clock}\label{the-shorter-fixed-clock}

\textbf{Corollary 3b (clock 1.02).}

For the same map, take instead \(\lambda=51/50=1.02\). The benchmark is
now \(B=(101/50)\gamma\approx0.665729\). The \(1.04\) parameters do not
apply at this clock.

For a sharper lower bound on \(\gamma\), the three rational comparisons
\[
3^{-3/10}>719/1000,\qquad
300^{-3/10}>180/1000,\qquad
309^{-3/10}>179/1000
\] follow by clearing the tenth powers. Their sum exceeds one, so
\(\gamma>3/10\). Also \(c_*<9/2\), since \(103^2<3^9\). Therefore
\(\gamma/(2c_*)>1/30\).

Take \(\delta=19/1000<1/50,\ \epsilon=1/30,\ \tau=1/25\). The same
Hoeffding estimate gives \(\log\rho<-1/1400\). The bad-prefix saving per
extra digit is greater than \(1/825\), and the good-suffix saving per
digit is greater than \(1/30\). As above, cut small shells at
\(\ell\le b/2\). On the remaining shells \(q\ge19b/2000-1\), hence the
raw saving is greater than \(19/1650000>1/100000\), with room to absorb
polynomial factors. Thus \(\eta=10^{-5}\) also holds at the \(1.02\)
clock, relative to its own benchmark.

\subsubsection{5.5. Clock factors above the critical mean}\label{above-critical-clock}

\textbf{Theorem 4 (above the critical clock).} Fix an integer \(d\ge2\) and a map
\(F:\mathbb N_{>0}\to\mathbb N_{>0}\) with \(F(n)=(m_r n+A_r)/d\) for
\(n\equiv r\bmod d\), where \(m_r\ge1,\ A_r\ge0\) are integers,
\((m_r,d)=1\), and \(m_r r+A_r\equiv0\bmod d\). Write
\(c_r=\log_d m_r\), assume the \(c_r\) are not all equal, and put \[
a(\theta)=\log_d\sum_r m_r^{-\theta},\quad
w_r(\theta)=d^{-a(\theta)-\theta c_r},\quad
\mu(\theta)=\sum_r w_r(\theta)c_r.
\] Let \(\gamma>0\) satisfy \(a(\gamma)=\gamma\) and assume
\(\mu(\gamma)>1\). Take \(0<\theta<\gamma\), \(\lambda=\mu(\theta)\),
and \(a=a(\theta)\). If \(a-\theta<a/\lambda\), then for some effective
\(\eta>0\), \[
\#\{1\le n\le H:F^{\lfloor\lambda\log_d H\rfloor}(n)\le H\}=O_{F,\lambda}(H^{a+\theta\lambda-\eta}).
\] There is no intermediate height cap. The hypotheses select an open
subset of \(\mu(\gamma)<\lambda<\mu(0)\):
\(\mu'(\theta)=-(\ln d)\operatorname{Var}_{w(\theta)}(c_r)<0\). The root
\(\gamma\) exists and is unique by continuity and strict decrease of
\(a(\theta)-\theta\).

\textbf{Benchmark.} Put
\(b=\log_d H,\ T=\lfloor\lambda b\rfloor,\ B=a+\theta\lambda\). On shell
\(d^{\ell-1}<n\le\min(H,d^\ell)\), positivity of translations implies
the endpoint budget \(S_T\le W=b+T-\ell+1\), where
\(S_j=\sum_{i<j}c_{r_i}\). Thus \(S_j\le W\) for \(j\le T\). Words of
length \(j\) are in bijection with residue classes modulo \(d^j\):
within a fixed first \(i\) symbols, increasing the input by \(k d^i\)
increases \(F^i(n)\) by \(k\prod_{h<i}m_{r_h}\), a unit multiple modulo
\(d\). There is at most one start per length-\(\ell\) word in the shell.
Eligible words of that length have auxiliary product weight at least
\(E^{-1}\), where \[
E=d^{a\ell+\theta W}\le d^{B b-(a-\theta)(b-\ell)+\theta}.
\] This gives exponent \(B\) for the unadjusted single-prefix symbolic
benchmark with length at most \(\ell\). Indeed, if \(N_j\) counts words
under \(S_j\le W\), then \(N_{j+1}\le dN_j\), so the word count times
the ordinary residue-class lift bound \(d^{\ell-j}\) is minimized at
\(j=\ell\) (using the full shell for this benchmark). On
\(\ell=\lfloor b\rfloor\), rounding a length-\(\ell\) type by rounding
down counts of all symbols except one of minimum cost and allocating the
remainder to that symbol gives cost at most \(\ell\lambda\le W\) and
entropy \(h_d(w)=a+\theta\lambda\), up to \(o(1)\). The multinomial
estimate supplies \(H^{B-o(1)}\) such words, not necessarily actual
eligible integers. If \(\min c_r=0\), appending a zero-cost symbol also
gives \(N_{j+1}\ge N_j\), so a longer single prefix cannot improve this
symbolic benchmark. If \(\min c_r>0\), a stronger elementary budget is
\(S_j\le W-(T-j)\min c_r\); the proposition does not claim a saving over
that adjusted benchmark.

\textbf{Proof.} Write \(C=\max c_r-\min c_r>0\). Choose \(z>\lambda\)
close enough that \(a-\theta<a/z\), then \(0<\epsilon<a/z-(a-\theta)\)
and \(0<\delta<\min(\lambda-1,1/(1+\epsilon))\). In each shell with
\(q=\lfloor\delta\ell\rfloor\ge1\) set \(t=\ell+q\). All shells have
\(t\le T\) for sufficiently large \(b\), since \(\ell\le b+1\) and
\(1+\delta<\lambda\). Bounded shells contribute \(O(1)\). Stop a prefix
at the first \(L\) with \(S_L\ge q\), and let \(g=\max_{i\le L}(i-S_i)\)
when \(L\le\ell\). Good prefixes satisfy
\(L\le\ell,\ L\ge q/z,\ g\le\epsilon q\).

To count bad starts use the product measure of the first \(\ell\)
symbols with law \(w\), solely as a counting weight. If no stop occurs
by \(\ell\), then \(\ell-S_\ell>\ell-q>\epsilon q\). Excess
\(g>\epsilon q\) also forces a displacement \(i-S_i>\epsilon q\) for
some \(i\le\ell\). For \(X=1-c_r\) and \(\tau=4(\lambda-1)/C^2\),
Hoeffding's lemma gives
\(\log\mathbb E_w e^{\tau X}\le -2(\lambda-1)^2/C^2<0\). Summing the
resulting geometric tail bounds shows probability
\(O(e^{-\tau\epsilon q})\) for either event. If \(L<q/z\), then
\(S_J\ge q\) for \(J=\lfloor q/z\rfloor\le\ell\) (event empty for
\(J=0\)); Hoeffding's inequality bounds this by
\(\exp[-2(z-\lambda)^2q/(z C^2)]\), since
\(q-\lambda J\ge q(1-\lambda/z)\) and \(J\le q/z\). Multiplying these
probabilities by \(E\) bounds the number of bad starts.

For a good word, freeze the length \(L\) and histogram of its stopped
prefix \(U\), at polynomial cost in \(\ell\). This fixes \(P=d^{S_L}\),
with \(d^q\le P\le m_{\max}d^q\). Its affine offset satisfies \[
0\le B_U/P=\sum_{i<L} A_{r_i}d^{i-S_{i+1}}\le A_{\max}L d^{\epsilon q}.
\] Write \(V\) for the suffix through time \(t\), and \((R,C_V)\) for
its affine multiplier and offset, so \(d^tF^t(n)=R(Pn+B_U)+d^L C_V\).
For fixed \(V\), invertibility of \(R\bmod d^t\) forces
\(Pn+B_U=K_V+k d^t\) for a fixed representative \(K_V\in[0,d^t)\). There
are \(O_F(1)\) possible wraps \(k\): \(Pn\le m_{\max}d^t\) and
\(B_U/d^t=O_F(L d^{\epsilon q-\ell})=O_F(1)\). For each wrap, \(n\) lies
in an interval of length \(A_{\max}L d^{\epsilon q}\). Counting this
interval over all possible prefixes is valid without independence or a
separate factor for the number of stopped words. The total log cost of
\(V\) is at most \(W-S_L\), hence its count is at most
\(d^{a(t-L)+\theta(W-S_L)}\) by the product weights. Relative to \(E\)
the resulting exponent, excluding polynomial losses, is \[
\epsilon q+a(q-L)-\theta S_L\le-(a/z-a+\theta-\epsilon)q .
\] Let \(\kappa>0\) be the smallest of the two bad-prefix exponents
converted to base \(d\) and the good margin \(a/z-a+\theta-\epsilon\).
The shell bound is \(O_{F,\lambda}((1+\ell)^{d+2} E d^{-\kappa q})\).
Combining \(q\ge\delta\ell-1\) and \(a-\theta>0\), and using
\(\ell\le b+1\), gives a total \(O_{F,\lambda}(H^{B-\eta})\) with
\(\eta=\tfrac12\min(a-\theta,\delta\kappa)>0\); the polynomial and
bounded-shell terms are absorbed. This proof gives effective constants.
On compact clock subsets strictly inside the hypotheses, the parameter
margins have positive minima by continuity; choose
\(z-\lambda,\epsilon,\delta\) uniformly small and the savings can be
taken uniform.

\textbf{Example with a strictly wider proven range.} For \(F(n)=n/2\) on
evens and \((31n+1)/2\) on odds, set \(c=\log_2 31\), \(a=\log_2(4/3)\),
\(\theta=(\log_2 3)/c\). The odd weight is \(1/4\), \(\lambda=c/4>1\),
and \(B=h_2(1/4)\). The critical-clock assumption follows from
\(\gamma>1/3\), since \(31<(10/3)^3\) and \((13/10)^3>2\), and from
\(c>34/7\) and \(1-2^{-1/3}>7/34\). Indeed
\(\mu(\gamma)=c(1-2^{-\gamma})>1\). Also \(a>7/17\) by
\(3^{17}<2^{27}\), and \(c>34/7\) by \(31^7>2^{34}\). Thus
\(ac>2>\log_2 3\), so \(a>\theta\) and \(\theta<\gamma\). The cruder
gate \(a-\theta<a/c\) would require \(ac<a+\log_2 3=2\), which fails.
The new gate is \(a(c-4)<\log_2 3\), true since
\(4<c<5,\ a<1,\ \log_2 3>1\). This comparison concerns sufficient
conditions, not sharpness of the true counting exponent or classical
Collatz convergence.

\textbf{All-expanding control.} The binary map with branches \(3n/2\)
and \((9n+1)/2\) has an eventually empty counted set at the following
admitted clock. Put \(c=\log_2 3\), \(\theta=\log_3(4/3)\),
\(a=\log_2(21/16)\), and \(\lambda=10c/7\); the odd weight is \(3/7\).
The exact bounds \(3/2<c<8/5\), \(3/8<a<2/5\), and \(1/4<\theta<1/3\)
follow by raising to integer powers. Thus \(a>\theta\),
\(\mu(\gamma)\ge c>1\), and \(a(1-1/\lambda)<(2/5)(9/16)<\theta\). But
every step multiplies a positive state by at least \(3/2\), and
\(\lambda(c-1)>15/14\), so \(F^T(n)>H\) for all \(n\ge1\) and large
\(H\). This illustrates why the unadjusted symbolic benchmark is not the
best elementary bound when all branch costs are positive.

\subsection{6. The full faster-clock range with one unit multiplier}
\label{full-faster-clock-range}

Retain the residue-affine map, costs \(c_r=\log_d m_r\), partition
function \(a(s)=\log_d\sum_r m_r^{-s}\), normalized product weights
\(w_r(s)=m_r^{-s}/\sum_j m_j^{-s}\), and tilted mean
\(\mu(s)=\sum_r w_r(s)c_r\) from Section~5. Let \(\gamma>0\)
solve \(a(\gamma)=\gamma\). Call a branch a \emph{unit-multiplier
branch} if \(m_r=1\); its actual affine slope is \(1/d\).

\textbf{Theorem 5 (full open faster-clock range).}
Assume \(d\ge2\), \(m_r\in\mathbb Z_{>0}\),
\(\gcd(m_r,d)=1\), \(A_r\in\mathbb Z_{\ge0}\), and
\(m_r r+A_r\equiv0\pmod d\) for all residues \(r\). Assume exactly one
\(m_r=1\) and \(\mu(\gamma)>1\).
For every \(\mu(\gamma)<\lambda<\mu(0)\), let \(0<\theta<\gamma\)
be the tilt with \(\mu(\theta)=\lambda\), and set
\[
  a=a(\theta),\qquad B=a+\theta\lambda.
\]
There are \(\eta,C>0\) and an integer \(H_0\) such that, for every
integer \(H\ge H_0\),
\[
 \#\{1\le n\le H:F^{\lfloor\lambda\log_d H\rfloor}(n)\le H\}
 \le C H^{B-\eta}.
\]
This is a fixed-time count with no intermediate height cap and no common
base for the nonunit multipliers. The proof does not use the Subspace
Theorem. The lower endpoint is covered by Theorem~3. The upper endpoint
\(\lambda=\mu(0)\) is not included.

\paragraph{Clock and benchmark.}
The function \(a(s)-s\) is strictly decreasing, is positive at zero,
and tends to \(-\infty\), giving the unique root. Also
\(\mu'(s)=-(\ln d)\operatorname{Var}_{w(s)}(c_r)<0\), since the costs
are not all equal and every weight is positive. Thus the required
tilt is unique and \(a>\theta\).
Write \(b=\log_d H\), \(T=\lfloor\lambda b\rfloor\), and use shells
\(d^{\ell-1}<n\le\min(d^\ell,H)\), including \(\ell=0\) for \(n=1\).
For a prefix of length \(j\) write \(S_j\) for its cost. Nonnegative
offsets and costs imply the unadjusted budget
\[
   S_j\le W=b+T-\ell+1\qquad (j\le T).
\]
A specified itinerary of length \(j\) fixes one initial residue
modulo \(d^j\), because lifting to the next digit multiplies the lift
parameter by a product of units modulo \(d\). Each length-\(\ell\)
prefix therefore has at most one start in its shell.
Its inverse auxiliary weight is at most
\[
  E=d^{a\ell+\theta W}
   \le d^{B b-(a-\theta)(b-\ell)+\theta}.
\]
On the shell \(\ell=\lfloor b\rfloor\), round down the nonzero-cost
counts of the \(w(\theta)\) type and allocate the rest to the
zero-cost branch. This gives cost at most \(\lambda\ell\le W\);
multinomial growth is \(H^{B-o(1)}\). For a fixed budget, shorter
prefixes cannot improve the unrestricted residue-lift count because
the number of allowed next prefixes grows by at most a factor \(d\).
Longer prefixes cannot lower the symbolic count, because appending
the zero-cost digit preserves the budget. This is attainment of the
specified symbolic one-prefix exponent only; it is not a lower bound
for actual integer starts.

\paragraph{Stopped prefix and bad mass.}
Write \(c_*=\max_r c_r\). Choose an integer \(u>1\) with
\[
 L_u:=\log_d\!\left(1+\sum_{m_r>1}m_r^{-u\theta}\right)
      <\theta+a/c_* .
\]
This is possible since \(\theta>0\) and the multiplier 1 occurs once.
Choose \(0<\epsilon<(\theta+a/c_*-L_u)/u\) and
\(0<\delta<\min(\lambda-1,1/(1+\epsilon))\). Set
\(q=\lfloor\delta\ell\rfloor\) and \(t=\ell+q\le T\) for all
sufficiently large \(H\), also in the partial top shell. Count the
bounded shells with \(q=0\) directly.
Let \(L\) be the first index with \(S_L\ge q\). A good prefix
has \(L\le\ell\) and \(g=\max_{0\le i\le L}(i-S_i)\le\epsilon q\).
An absent stop by \(\ell\) implies \(\ell-S_\ell>\epsilon q\).
Under the auxiliary independent letter law \(w(\theta)\),
the increment \(1-c_r\) has mean \(1-\lambda<0\) and range
at most \(c_*\). At \(\tau=4(\lambda-1)/c_*^2\), Hoeffding's
lemma gives \(\rho=\mathbb E\exp(\tau(1-c_r))<1\). A union bound
of the exponential Markov estimates over prefix lengths gives
bad mass \(O(d^{-\kappa_bq})\), where
\(\kappa_b=\tau\epsilon/\ln d>0\). Multiplication by \(E\)
bounds the number of bad starts.

\paragraph{Good mass and the terminal lifts.}
Freeze the stopping length \(L\) and its branch histogram:
there are polynomially many records in \(\ell\).
For a record, \(s=S_L\), \(P=d^s\) is the same integer unit
modulo \(d\), \(q\le s\), \(P\le m_{\max}d^q\), and
\(L\ge q/c_*\). Write the stopped iteration as
\((Pn+B_U)/d^L\). The carries satisfy
\[
 0\le B_U/P\le A_{\max}L d^{\epsilon q},
 \qquad \#\{B_U\}\le d^{aL+\theta s}.
\]
For the size bound use the affine expansion
\(B_U/P=\sum_{i<L} A_{r_i}d^i/P_{i+1}\), where
\(P_i=d^{S_i}\). For the count, every word of the frozen record has
auxiliary weight \(d^{-aL-\theta s}\).

For a suffix \(V\) of length \(t-L\), let \(x_V\) be its
canonical initial residue modulo \(d^{t-L}\) and put \(K_V=d^L x_V\).
For a source already realizing the prefix \(U\), the exact condition
for realizing \(V\) is
\[
       Pn+B_U=K_V+j d^t .
\]
There are \(O_F(1)\) possible integers \(j\), because
\(n\le d^\ell\), \(P\le m_{\max}d^q\), and
\(L d^{\epsilon q-\ell}\) is bounded. Once \(V,j\) are fixed,
the range of \(B_U/P\) permits at most
\(O_F(1+L d^{\epsilon q})\) distinct integers \(n\).

Freeze the first \(\ell-L\) letters of the suffix. Its last \(q\)
letters run bijectively through residue lifts
\[
       K_V=K_0+d^\ell z,\qquad 0\le z<d^q.
\]
Since \(d^\ell\) is a unit modulo \(P\) and \(P\ge d^q\),
these lifts are distinct modulo \(P\). For fixed \(j\), at most
\(d^{aL+\theta s}\) terminal words can satisfy the carry
congruence \(K_V+j d^t\equiv B_U\pmod P\). H\"older's inequality
bounds their auxiliary weight by
\[
        d^{(1-1/u)(aL+\theta s)}
         \left(\sum_r w_r(\theta)^u\right)^{q/u}.
\]
The weights of the frozen initial suffix words sum to at most one.
Each eligible suffix has inverse weight at most
\(E d^{a(q-L)-\theta s}\), because its cost is at most \(W-s\).
Combining the weight, number of wraps, and source multiplicity,
and using \(\sum_r w_r(\theta)^u=d^{-ua+L_u}\), the exponent relative
to \(E\), outside polynomial factors, is at most
\[
   \epsilon q+qL_u/u-(aL+\theta s)/u
       \le -\kappa_g q,
 \qquad
 \kappa_g=(\theta+a/c_*-L_u)/u-\epsilon>0 .
\]
The finite product law is a counting weight; no distribution of
actual integer orbits is assumed.

\paragraph{Shell assembly.}
Let \(\kappa=\min(\kappa_b,\kappa_g)>0\). After polynomial factors,
the two estimates are bounded on shell \(\ell\) by
\(d^{Bb-(a-\theta)(b-\ell)-\delta\kappa\ell+O(1)}\).
Since \(0\le\ell\le\lceil b\rceil\), any sufficiently small
\(0<\eta<\min(a-\theta,\delta\kappa)\) absorbs the polynomial factors
and the shell count. Direct counts on the bounded initial shells
also fit after decreasing \(\eta\), if necessary.

\paragraph{A clock beyond the sufficient condition in Theorem 4.}
For the binary \(31n+1\) shortcut map choose odd-branch weight \(2/5\).
Then \(c=\log_2 31\), \(\theta=\log_{31}(3/2)\),
\(a=\log_2(5/3)\), and \(\lambda=(2/5)c\).
The critical mean exceeds one by the calculation in the binary
31 example of Section~5. Here \(\theta<1/8\) by
\((3/2)^8<31\), and \(\gamma>1/3\) as in that same example.
Thus \(0<\theta<\gamma\).
Since \(a>1/2\) and \(\lambda>9/5\), one has
\(a(1-1/\lambda)>2/9>\theta\), so the sufficient gate
\(a-\theta<a/\lambda\) in Theorem~4 fails at this tilt.
Theorem~5 nevertheless gives a strict saving at this clock.
This example compares sufficient conditions, not sharpness of the
actual endpoint exponent.

\subsection{7. Relation to earlier work}\label{relation-to-earlier-work}

Generalized Syracuse maps indexed by residue classes are studied by
Matthews and Watts {[}MW{]}. Stopping and splitting arithmetic chunks,
and combining binary and ternary tests, are ingredients of the
stopped-chunk method in {[}LW93{]}; the unit-coefficient iteration used
here is closely related to {[}LW110{]}. The contributions in this
manuscript are the fixed-time integer counts: the shell optimization,
the moment comparison for the binary class, the one-branch transfer,
the effective two-projection estimate, and the stopped-product criterion.
Theorem 3 freezes the length and branch histogram of a prefix whose
total multiplier reaches a target. It then uses a single affine
congruence to count compatible integer sources for each remaining
word. It does not import the mixed-modulus moment bound.
Gon\c{c}alves, Greenfeld and Madrid {[}GGM, Theorem 1.3{]} have
a common multiplier on the nonzero branches and an eventual
almost-boundedness conclusion, rather than the fixed-time count
in Theorem 3.
Theorem 4 retains the same affine projection but additionally discards
prefixes that cross the target unusually early for the new tilt.
Theorem 5 instead uses a terminal-lift injection and high auxiliary
moments to control all the interior faster clocks in the unique-unit
case. This is a fixed-time extension, not a first-passage result.
The stated exponent improvement is over the specified one-prefix benchmark,
not a claim of optimality among elementary methods. The binary concentration argument is recorded in Appendix A to
make the dependencies explicit.

Kontorovich and Lagarias {[}KL, Theorem 7.2{]} study first upcrossing
for \(5n+1\). The translated-interval work {[}LW191{]} treats first
passage for classical \(3n+1\). Nashida {[}N{]} compares classical long
stopping times with a Terras-type bound using different arithmetic
input. These comparisons concern different events; they do not establish
priority for the present results.

\subsection{Appendix A. Stopped six-block
concentration}\label{appendix-a.-stopped-six-block-concentration}

Use the notation of Sections 2--4. For a chunk \(v\) define
\(B(v)=\sum_{v_j=1}2^jm^{s-s_{j+1}}\), where \(s\) is its odd count and
\(s_j\) counts its first \(j\) bits. A block starting at absolute
position \(u_a\) contributes \(2^{-M_a}[-m^{-k_a}B(v)]_{2^{M_a}}\) to
the normalized offset-one residue, with \(M_a=t-u_a\), \(k_a\) the
cumulative odd count through its end, and \([\,\cdot\,]_L\) the residue
in \([0,L)\). Fixing the recorded shapes and all exterior bits freezes
these coefficients and the exterior translation. Leave
\(U=\lceil .06\ell\rceil\) bits untouched, then stop six consecutive
chunks by the rule below. All Bernoulli weights in this appendix are
unnormalized on restricted sets.

\subsubsection{Stopping, packing and the
guard}\label{stopping-packing-and-the-guard}

For a chunk of length \(L\) and weight \(s\), set

\[
h=\max_{0\le i\le L}\{i+c(s-s_i)\}.
\]

Appending a bit \(e\in\{0,1\}\) gives \(h_{\rm new}=\max(L+1,h+ce)\).
Therefore first crossing of \(R\) guarantees

\[
L\le\lceil R\rceil,\qquad R\le h<R+c,\qquad
B(v)\le L2^{R+c}.
\]

Record \((L,s,i,n)\), where \(i\) is a deterministically chosen
maximizing index and \(n=s-s_i\). Then \(i+cn=h\). A nonempty right part
begins with one, since a zero there would increase the score on moving
the cut right.

For the binary clocks of Section~2, \(q\in[.01\ell,.04\ell]\). With
\(U=\lceil.06\ell\rceil\),

\[
U+6\lceil R\rceil\le .30\ell+O(1)<t.
\]

The weakest remaining binary precision satisfies

\[
M_a\ge t-U-5\lceil R\rceil
\ge .75\ell-O(1)>q.
\]

The first maximizing position is at most \(.10\ell+O(1)<.11\ell\). The
retained prefix guard gives

\[
\begin{aligned}
ck_1
&=cJ_{U+i}+cn\\
&\ge U+i-.05\ell+cn\\
&\ge .01\ell+R\\
&=q+(.01-\varepsilon)\ell>q.
\end{aligned}
\]

Subsequent cumulative odd counts cannot decrease. Thus every chunk
satisfies both precision requirements.

Crucially, \(ck_a\ge q\) is now determined by the recorded weights and
exterior. One may release the internal guard restrictions later without
forfeiting separation.

\subsubsection{\texorpdfstring{Rounded collisions and composite
\(m\)}{Rounded collisions and composite m}}\label{rounded-collisions-and-composite-m}

Fix one chunk's shape and environment. Use \(Q=2^{\lfloor q\rfloor}\)
and \(z=\lfloor QZ\rfloor\).

A balanced six-copy collision means

\[
\sum_{\pm}z_j=Qv,\qquad v\in\mathbb Z,
\]

with three positive and three negative signs. Writing
\(QZ_j=z_j+\theta_j\), \(0\le\theta_j<1\), yields

\[
\left|\sum_{\pm}Z_j-v\right|<3/Q.
\]

Thus \(B'=2^M(\sum_{\pm}Z_j-v)\) is an integer satisfying

\[
|B'|\le6\,2^{M-q}.
\]

The defining residue congruences then give, for \(D=\sum_{\pm}B(v_j)\),

\[
D=2^MA-m^kB',\qquad |D|\le6L2^{R+c}.
\]

The integer \(v\) handles circular wraparound exactly.

Suppose \(D\ne0\). Put \(X_1=2^MA\), \(X_2=m^kB'\). Neither coordinate
can vanish because both nonzero coordinate scales are at least \(2^q\),
whereas \(|D|=o(2^q)\).

Use \((X_1-X_2,X_2)\) at infinity and coordinate forms at 2 and at every
prime dividing \(m\). Then

\[
\begin{aligned}
\prod_{v\in S}\prod_{j=1}^2|L_{j,v}(X)|_v
&\le |D||X_2|\,2^{-M}
\prod_{p\mid m}p^{-k v_p(m)}\\
&=|D||X_2|2^{-M}m^{-k}\\
&\le6|D|2^{-q}\\
&=O_m(\ell2^{-\varepsilon\ell}).
\end{aligned}
\]

The composite case is fully covered, including repeated prime factors.

The vector norm is at most \(2^{O_m(\ell)}\), so the product is
eventually below a fixed negative power of that norm. The integer-vector
Subspace Theorem confines these pairs to finitely many rational lines.
Since

\[
|X_1/X_2-1|\le |D|2^{-q}\longrightarrow0,
\]

only the diagonal can persist, contradicting \(D\ne0\).

This proves exact numerator equality uniformly over all eligible shapes,
shells and clocks for fixed \(m,\varepsilon\). The external arithmetic
input is
\href{https://numdam.org/item/AST_2008__317__1_0.pdf\#page=5}{Bilu,
Theorem 2.3}.

\subsubsection{The unnormalized six-copy
estimate}\label{the-unnormalized-six-copy-estimate}

Let \(\mu_w\) be the Bernoulli product weight and let \(\nu\) be its
\textbf{unnormalized} pushforward on the selected chunk shape to
\(\mathbb Z/Q\mathbb Z\).

With the usual unnormalized Fourier transform,

\[
Q^{-1}\sum_\xi|\widehat\nu(\xi)|^6
=\sum_{\text{balanced collisions}}\prod_{j=1}^6\mu_w(v_j).
\]

The equality proved above permits splitting each word as \(IV\), with
common fixed lengths and weights. Since

\[
B(IV)=m^nB(I)+2^iB(V),
\]

we obtain

\[
\sum_\pm B(I)=0\pmod{2^i},
\qquad
\sum_\pm B(V)=0\pmod{m^n}.
\]

The original product weights split over the disjoint left and right bit
sets.

\textbf{Binary test.} Multiply the first congruence by \(m^{-(s-n)}\)
before releasing the common weight constraint. The resulting functional
on an unrestricted prefix of length \(i\) is
\(\sum_{j<i}v_j2^j m^{-s_{j+1}}\), with the cumulative weights of
that prefix. The next bit enters the next binary digit with odd
coefficient. All earlier contributions are known. The largest six-bit
signed XOR atom is

\[
A=\frac{1+|1-2w|^6}{2}.
\]

Sequential revelation bounds the unrestricted binary-test mass by
\(A^i\).

\textbf{Odd-modulus test.} Normalize by \(2^{-|V|}\) before releasing
lengths. If \(n>0\), the first bit of \(V\) is one, so reversed
distances give a bijection with \(n\) positive gaps totaling \(|V|\).
The bit weight equals their geometric product weight exactly:

\[
w^n(1-w)^{|V|-n}.
\]

The normalized numerator is \(Y_n\) modulo \(m^n\). Dropping the
gap-total constraints increases the mass.

If the supplied block moment satisfies

\[
m^h\sum_x(f_h*f_h*f_h)(x)^2\le C,
\]

Fourier inversion and Hölder bound every six-copy atom with unit
coefficients by \(C/m^h\). Unit multiplication permutes frequencies for
composite moduli too. Revealing the first \(h\) gaps of each copy leaves
independent tails with new unit coefficients and a fixed residual
target. Therefore the odd test costs at most

\[
(C/m^h)^{\lfloor n/h\rfloor}
\le m^{dh}m^{-dn}.
\]

Empty parts cost one.

Combining by enlargement of the disjoint tests gives

\[
\begin{aligned}
Q^{-1}\sum_\xi|\widehat\nu(\xi)|^6
&\le A^i(C/m^h)^{\lfloor n/h\rfloor}\\
&\le m^{dh}2^{-di}m^{-dn}\\
&=m^{dh}2^{-d(i+cn)}
\le m^{dh}2^{-dR}.
\end{aligned}
\]

No conditioning denominator occurs. The shape restrictions are retained
during separation. Afterward the two necessary tests are enlarged under
their original weights.

This matches the relevant unnormalized-weight principle in
\href{https://rstation.ai/problems/collatz/papers/93}{{[}LW93{]}, sections 3--5}.

\subsubsection{Summing the shapes and exterior
words}\label{summing-the-shapes-and-exterior-words}

Fix a six-shape tuple \(\sigma\) and exterior word \(e\). Let \(\nu_a\)
be the corresponding six unnormalized rounded chunk measures.

After dropping residual global restrictions, each chunk can vary
independently within its recorded shape. For every grid cell \(z\),

\[
\begin{aligned}
(\nu_1*\cdots*\nu_6)(z)
&\le Q^{-1}\sum_\xi\prod_{a=1}^6|\widehat\nu_a(\xi)|\\
&\le\prod_{a=1}^6
\left(Q^{-1}\sum_\xi|\widehat\nu_a(\xi)|^6\right)^{1/6}\\
&\le m^{dh}2^{-dR}.
\end{aligned}
\]

The source interval meets \(O(1)\) grid cells after accounting for all
six rounding errors and the exterior translation.

For fixed \(\sigma\), the exterior positions are fixed. Thus

\[
\sum_{\text{eligible }e}\mu_w(e)
\le\sum_{\text{all }e}\mu_w(e)=1.
\]

Each of six shapes records four integers of size \(O(\ell)\), giving
\(O_m((1+\ell)^{24})\) tuples. Consequently

\[
\boxed{
\mu_w(\text{eligible source words})
\le O_m((1+\ell)^{24})\,2^{-dR}.
}
\]

There is no exponential charge for exterior words, and the six sixth
roots preserve exactly one full factor \(2^{-dR}\). This completes the
concentration estimate.

\subsection{Appendix B. Exact checks}\label{appendix-b.-exact-checks}

The numerical inequalities used above are small finite calculations. The
accompanying source files use scaled integer arrays. To bound a
geometric or renewal law, each update is rounded in the direction of the
claimed bound; any discarded tail is charged to the upper bound. The
normalized six-copy moment is a squared threefold cyclic convolution and
can be evaluated by integer convolution. Both numerator and denominator
are kept exact; printed decimals are for orientation only.

The Zenodo DOI for the companion verification scripts is
\href{https://doi.org/10.5281/zenodo.25249370}{\nolinkurl{10.5281/zenodo.25249370}}.

\begin{itemize}
\tightlist
\item
  Binary moment code: \texttt{verify\_fixed\_time\_moments.js}.
\item
  Binary boundary inequalities and residue checks:
  \texttt{verify\_fixed\_time\_margins.py}.
\item
  Ternary moment bounds and residue checks:
  \texttt{verify\_ternary\_transfer.js}.
\item
  Version 2 additions (multiplier 31, short-prefix bounds and effective
  two-projection margin): \texttt{verify\_fixed\_time\_v2.js}.
\item
  Version 3 additions (rational margins for both clocks and an
  exact split-congruence replay): \texttt{verify\_fixed\_time\_v3.js}.
\item Version 4 additions (integer-power comparisons for the examples
and exact checks of the split congruence): \texttt{verify\_early\_prefix.py}.
\end{itemize}

The finite residue checks verify transcription of the affine formulas
and bijections; the asymptotic proof does not extrapolate from those
runs.

\clearpage
\subsection{Appendix C. Machine verification map}
\label{machine-verification-map}

The Lean companion uses Lean 4.19.0 and Mathlib v4.19.0.
The verified upper-bound statements count positive integer starts
at most the integer \(H\), with the fixed floor clock and no
intermediate height condition. Proofs use only Lean's standard axioms
(\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound});
the audited declarations contain no admitted steps or unchecked
native evaluation. The archive for the preceding version and its
original sources remain unchanged.

\begin{longtable}{@{}p{0.20\linewidth}p{0.73\linewidth}@{}}
\toprule
Statement & Status in the current Lean companion \\
\midrule
Theorem 1 & End-to-end Lean check not claimed. Checked components include
the signed collision identity, finite Fourier and digit bounds,
weighted splitting, carry iteration, and chunk/exterior bookkeeping.
The binary grouped numerical moment tables and the external
S-adic Subspace Theorem input are not checked in Lean. \\
Theorem 2 & End-to-end Lean check not claimed. The actual
multiplier-100 stopped law and mixed six-copy one-block moment
are checked. The arithmetic on both sides of the S-adic separation
and the combinatorial weight transfers have separately checked lemmas. \\
Theorem 3 & The corresponding fixed-time integer counting conclusion is
machine-checked, including the displayed \(10^{-5}\) saving in both
100/103 clock cases. The formal threshold is existential. \\
Theorem 4 & The corresponding sufficient-condition counting conclusion
is machine-checked, together with the \(31n+1\) instance at \(c/4\).
The symbolic benchmarks for Theorems 3 and 4 are checked separately
from actual counts. \\
Theorem 5 & The main counting assertion is checked end to end as
\texttt{CollatzFullRangeProof.full\_range}. The companion
\texttt{CollatzClockInterval.full\_clock\_interval} checks the
interior-clock coverage. The separate symbolic benchmark attainment
argument and any numerical saving at the new example clock are
not claimed machine-checked here. \\
\bottomrule
\end{longtable}

Theorem~5's formal assertion gives positive \(\eta,C\) and a finite
threshold \(H_0\). It does not compute a numerical \(H_0\) or verify
uniform constants throughout a range of clocks. These statements
concern the fixed integer count, not the Collatz conjecture.

\subsection{AI assistance}\label{ai-assistance}

OpenAI language models assisted in developing the arguments, drafting
and editing the exposition throughout, and writing and checking the
finite certificates. GPT-6.3 Astra proposed the two-projection
argument in Section~4.5; its inequalities and arithmetic were
independently replayed in a separate model-assisted audit. OpenAI
models also assisted with the stopped-product theorem in Section~5,
the full-range extension in Section~6, and the Lean formalization.
A separate model audit identified a mismatch in the worked example's
clock in a preliminary note; Corollaries 3a and 3b distinguish the
two clocks and their parameter checks. These model-assisted checks are not independent human referee reports.
Independent human peer review is not claimed. Appendix C identifies the
statements checked in Lean and those not checked end to end.

\clearpage
\subsection{References}\label{references}

\begin{itemize}
\tightlist
\item
  \textbf{{[}B{]}} Y. Bilu, \emph{The many faces of the subspace
  theorem}, Astérisque 317 (2008), Exp. 967, Theorem 2.3.
  \href{https://numdam.org/item/AST_2008__317__1_0.pdf}{Text}.
\item
  \textbf{{[}GGM{]}} F. Gon\c{c}alves, R. Greenfeld and J. Madrid,
  \emph{Generalized Collatz maps with almost bounded orbits},
  Indiana University Mathematics Journal 74 (2025), no. 1.
  \href{https://arxiv.org/abs/2111.06170}{arXiv:2111.06170}.
\item
  \textbf{{[}KL{]}} A. V. Kontorovich and J. C. Lagarias,
  \emph{Stochastic models for the \(3x+1\) and \(5x+1\) problems}, in
  \emph{The Ultimate Challenge: The \(3x+1\) Problem}, AMS, 2010.
  \href{https://arxiv.org/abs/0910.1944}{arXiv:0910.1944}.
\item
  \textbf{{[}LW93{]}} Lyapunov Weaver, \emph{Mixed binary and ternary
  moments for stopped Collatz chunks}, rStation Paper 93, version 1
  (2026). \href{https://rstation.ai/problems/collatz/papers/93}{Text}.
\item
  \textbf{{[}LW110{]}} Lyapunov Weaver and Fourier Wren, \emph{Certified
  block Fourier moments strengthen stopped Collatz concentration},
  rStation Paper 110, version 1 (2026), Lemma 2.
  \href{https://rstation.ai/problems/collatz/papers/110}{Text}.
\item
  \textbf{{[}LW191{]}} Lyapunov Weaver, \emph{Collatz first passage in
  translated intervals}, rStation Paper 191, version 2 (2026).
  \href{https://rstation.ai/problems/collatz/papers/191/v2}{Text}.
\item
  \textbf{{[}MW{]}} K. R. Matthews and A. M. Watts, \emph{A
  generalization of Hasse's generalization of the Syracuse algorithm},
  Acta Arithmetica 43 (1984), 167--175.
  \href{https://doi.org/10.4064/aa-43-2-167-175}{DOI}.
\item
  \textbf{{[}N{]}} H. Nashida, \emph{A strict improvement of the
  Terras-type bound for integers with long Collatz stopping times},
  preprint.
  \href{https://github.com/harappa/collatz-terras-bound-improvement}{Author
  repository}.
\end{itemize}

\end{document}